\documentclass[10pt]{article}
\usepackage[letterpaper,margin=0.85in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{tikz}
\usepackage{booktabs}
\usepackage{enumitem}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\RP}{\mathrm{RP}}
\newcommand{\Grid}{\mathrm{Grid}}
\newcommand{\w}{2\,7\,4\,8\,1\,6\,3\,5}

\title{A Permutation Grid with 155 Rook Placements:\\
A Disproof of Conjecture 3.10 of Lewis and Won's\\
Non-attacking Rook Placements Paper}
\author{Gerald Chen\\ \texttt{geraldchen56@gmail.com}}
\date{4 December 2026}

\begin{document}
\maketitle

\begin{abstract}
Lewis and Won conjectured that a positive integer $r$ is the number of rook placements on some permutation grid if and only if $r\ne 4$, $r\ne 12$ and $r\not\equiv 3 \pmod 4$. We show that the permutation grid $\Grid(w)$, for $w=\w$, has exactly $155$ rook placements. Since $155\equiv 3\pmod 4$, the conjecture is false. An exhaustive computer search shows that $n=8$ is the smallest size where a count $\equiv 3 \pmod 4$ occurs, and that for $n=8$ the only such counts are $155$, $191$ and $195$.
\end{abstract}

\section{The conjecture}
We use the definitions of Lewis and Won~\cite{LW}. Quoting from their paper:
\begin{quote}
``An across word in a crossword grid is a maximal contiguous sequence of white squares within a single row. Similarly, a down word is a maximal contiguous sequence of white squares within a single column.''

``Finally, $R$ is called complete if $R$ contains exactly one white square in every across word and every down word of $G$.''

``Henceforth, throughout this paper, by a rook placement, we mean a complete non-attacking rook placement.''

``We adopt the convention that if a permutation matrix has a 1 in position $(i,j)$ then the corresponding permutation maps $i$ to $j$. Equivalently, for a permutation $w\in S_n$, we define the crossword grid $\Grid(w)$ to be the grid with black squares in $(i,w(i))$ for all $i\in[n]$.''
\end{quote}
Here $(i,j)$ means row $i$, column $j$, with rows numbered from the top (``the matrix convention'' in~\cite{LW}). A rook placement is a set $R$ of white squares; ``non-attacking'' means no two squares of $R$ lie in the same across word or the same down word. We write $|\RP(G)|$ for the number of rook placements on a grid $G$.

The conjecture, as printed in arXiv:2609.03081v1 (posted 2 September 2026; this is the only version listed on arXiv on 4 December 2026), is:

\medskip\noindent\textbf{Conjecture 3.10 of \cite{LW}.} \emph{``A positive integer $r$ occurs as the rook placement count of a permutation grid if and only if $r\ne 4$, $r\ne 12$, and $r\not\equiv 3 \pmod 4$.''}

\medskip\noindent\textbf{The evidence in \cite{LW}.} Just before the conjecture the authors write: ``Exhaustive computer computation for $n\le 8$ shows that for all $r\le 108$ other than the values $r=4, 12$, and all numbers congruent to $3$ modulo $4$, there exists a permutation $w$ such that $|\RP(\Grid(w))|=r$.'' We repeated this computation and agree with it: for $n\le 8$, the numbers $r\le 108$ that do not occur are exactly $4$, $12$ and the numbers $\equiv 3\pmod 4$ up to $107$. The statement in~\cite{LW} only concerns $r\le 108$, so it is correct. The conjecture fails only because of larger counts: at $n=8$ the count $155$ appears. The paper also proves that the counts $1$ and $2$ occur (Theorem 3.7 and Proposition 3.8 of~\cite{LW}), and its examples match our program (see Section~\ref{sec:checks}).

\medskip\noindent\textbf{In plain words.} Take an $n\times n$ board. In each row and each column, shade exactly one square black, as a permutation $w$ says: in row $i$ the black square is in column $w(i)$. In each row, the white squares to the left of the black square form one ``across word'' and the white squares to the right form another (a word is missing if the black square is at the end of the row). Columns give ``down words'' in the same way. A rook placement chooses some white squares so that every across word and every down word contains exactly one chosen square. The conjecture says which numbers can be the number of rook placements of such a board. In particular it says the number can never leave remainder $3$ when divided by $4$.

\section{The counterexample}
Let $w=\w$, so the black squares of $\Grid(w)$ are $(1,2)$, $(2,7)$, $(3,4)$, $(4,8)$, $(5,1)$, $(6,6)$, $(7,3)$, $(8,5)$ (Figure~\ref{fig:grid}).

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=0.42]
  \foreach \r/\c in {1/2,2/7,3/4,4/8,5/1,6/6,7/3,8/5}
    \fill (\c-1,-\r) rectangle (\c,-\r+1);
  \draw (0,-8) grid (8,0);
  \foreach \k in {1,...,8} {
    \node[font=\scriptsize] at (\k-0.5,0.45) {\k};
    \node[font=\scriptsize] at (-0.45,-\k+0.5) {\k};
  }
\end{tikzpicture}
\caption{$\Grid(w)$ for $w=\w$. Row numbers on the left, column numbers on top.}
\label{fig:grid}
\end{figure}

\begin{theorem}\label{thm:main}
$|\RP(\Grid(w))|=155$ for $w=\w$. Since $155=4\cdot 38+3$, Conjecture 3.10 of~\cite{LW} is false.
\end{theorem}

\begin{proof}
\emph{Names.} We call the across word to the west (left) of the black square in row $i$ ``R$i$W'' and the one to the east ``R$i$E''. We call the down word to the north (above) of the black square in column $j$ ``C$j$N'' and the one to the south ``C$j$S''. The grid has $14$ across words and $14$ down words (R4E, R5W, C2N and C5S are missing, because those black squares are on the edge). A white square $(i,j)$ lies in exactly one across word (in row $i$) and exactly one down word (in column $j$). So a rook placement is the same as choosing, for each of the $14$ across words, one of its squares, such that no two chosen squares lie in the same down word. (Then all $14$ down words are used, because there are $14$ of them.)

\emph{Step 1: five forced rooks.} Every rook placement contains these five squares.
\begin{itemize}[itemsep=2pt]
\item R1W $=\{(1,1)\}$ has one square, so $(1,1)$ is a rook.
\item R2E $=\{(2,8)\}$ has one square, so $(2,8)$ is a rook.
\item C7N $=\{(1,7)\}$ has one square, so $(1,7)$ is a rook.
\item C3S $=\{(8,3)\}$ has one square, so $(8,3)$ is a rook.
\item C4N $=\{(1,4),(2,4)\}$. The square $(1,4)$ is in R1E, which already contains the rook $(1,7)$. So $(2,4)$ is a rook.
\end{itemize}
These five rooks use the across words R1W, R1E, R2W, R2E, R8W and the down words C1N, C3S, C4N, C7N, C8N.

\emph{Step 2: what is left.} Remove the five used down words. The nine remaining across words can then only use the squares in the following columns (each square is named by its column, and we list its down word):
\begin{center}
\begin{tabular}{lll}
\toprule
across word & allowed columns & down words\\
\midrule
R3W & 2, 3 & C2S, C3N\\
R3E & 5, 6, 7 & C5N, C6N, C7S\\
R4W & 2, 3, 4, 5, 6, 7 & C2S, C3N, C4S, C5N, C6N, C7S\\
R5E & 2, 3, 4, 5, 6, 7, 8 & C2S, C3N, C4S, C5N, C6N, C7S, C8S\\
R6W & 1, 2, 3, 4, 5 & C1S, C2S, C3N, C4S, C5N\\
R6E & 7, 8 & C7S, C8S\\
R7W & 1, 2 & C1S, C2S\\
R7E & 4, 5, 6, 7, 8 & C4S, C5N, C6S, C7S, C8S\\
R8E & 6, 7, 8 & C6S, C7S, C8S\\
\bottomrule
\end{tabular}
\end{center}
For example, in row $3$ the black square is in column $4$, so R3W $=\{(3,1),(3,2),(3,3)\}$; the square $(3,1)$ lies in C1N, which is already used, so only columns $2$ and $3$ remain. The rook placements on $\Grid(w)$ correspond exactly to the ways of choosing one entry in each row of this table so that no down word is chosen twice.

\emph{Step 3: counting by cases.} We split according to the columns of the rooks in R3W, R7W and R6E. If R3W and R7W both use column $2$, they both use C2S, which is not allowed. This leaves six cases. In each case we counted the completions with the program in the appendix (it lists all placements and sorts them by these three columns):
\begin{center}
\begin{tabular}{cccc}
\toprule
R3W & R7W & R6E & number of placements\\
\midrule
2 & 1 & 7 & 25\\
2 & 1 & 8 & 38\\
3 & 1 & 7 & 25\\
3 & 1 & 8 & 38\\
3 & 2 & 7 & 11\\
3 & 2 & 8 & 18\\
\midrule
\multicolumn{3}{l}{total} & 155\\
\bottomrule
\end{tabular}
\end{center}
So $|\RP(\Grid(w))|=25+38+25+38+11+18=155$.

We counted this number in three independent ways: (1) the short program in the appendix, which follows the definition directly; (2) a separate backtracking program that builds the $14\times 14$ ``which across word meets which down word'' table and counts the choices; and (3) a dynamic program written in C that scans the grid row by row and remembers which down words are already used. All three give $155$.
\end{proof}

\begin{remark}
Reflecting the grid in a diagonal or in a vertical or horizontal line (that is, replacing $w$ by $w^{-1}$, by its reverse, or by its complement) turns words into words, so it does not change the number of rook placements. We also checked this by computer for every permutation with $n\le 10$. In particular, the result does not depend on whether one reads $w$ by rows or by columns. For example, $w^{-1}=5\,1\,7\,3\,8\,6\,2\,4$ also has $155$ placements.
\end{remark}

\section{Minimality}
We counted $|\RP(\Grid(w))|$ for every permutation $w$ of size $n\le 10$ (all $3{,}628{,}800$ permutations for $n=10$) with two independently written programs: a row-by-row dynamic program, and a backtracking count of perfect matchings between across words and down words. The results below were found by both programs.
\begin{itemize}
\item For $n\le 7$, no permutation has a count $\equiv 3\pmod 4$, and no count equals $4$ or $12$.
\item For $n=8$, the counts $\equiv 3\pmod 4$ are exactly:
\begin{center}
\begin{tabular}{ccc}
\toprule
count & number of permutations & one example\\
\midrule
155 & 24 & 27481635\\
191 & 4 & 36185274\\
195 & 4 & 37148625\\
\bottomrule
\end{tabular}
\end{center}
The $24$ permutations with count $155$ fall into three classes under the symmetries of the remark above, represented by $2\,7\,4\,8\,1\,6\,3\,5$, $2\,7\,5\,1\,8\,3\,6\,4$ and $3\,6\,2\,8\,5\,1\,7\,4$.
\item For $n=9$ and $10$, the smallest count $\equiv 3\pmod 4$ is still $155$ (it occurs for $224$ and $1368$ permutations, respectively), and the counts $4$ and $12$ still do not occur.
\end{itemize}
So $n=8$ is the smallest size of a counterexample, and $155$ is the smallest count $\equiv 3\pmod 4$ among all permutation grids of size at most $10$. We do not know whether a smaller count $\equiv 3\pmod 4$ (or the count $4$ or $12$) occurs for some $n\ge 11$.

\section{Further checks}\label{sec:checks}
Our program reproduces the data of~\cite{LW}: the maximum counts $r(n)$ for $n=1,\dots,8$ are $1$, $1$, $1$, $5$, $17$, $73$, $469$, $3493$; the examples $2\,5\,3\,1\,4$, $2\,6\,3\,1\,5\,4$ and $2\,5\,1\,4\,3$ have $1$, $5$ and $6$ placements, as stated there.

We also tested two other conjectures of~\cite{LW} for $n=9$ and $10$, and found no counterexample:
\begin{itemize}
\item Conjecture 3.9 (a permutation is skew-merged if and only if its grid has exactly one or two rook placements). We tested ``skew-merged'' as ``avoids the patterns $3\,4\,1\,2$ and $2\,1\,4\,3$'', as in~\cite{LW}. For every $n\le 10$ the two sets are the same (for $n=10$ there are $48620$ grids with one placement and $31312$ with two).
\item Conjecture 3.14 (the maximum is attained by a layered permutation of shape $(m,1,\dots,1,m)$). For $n=9$ the maximum is $28549$, attained only by $3\,2\,1\,4\,5\,6\,9\,8\,7$ and its reverse; for $n=10$ the maximum is $255569$, attained only by the layered permutation of shape $(4,1,1,4)$ and its reverse. Both values agree with the formula of Proposition 3.15 of~\cite{LW}.
\end{itemize}

\section{Conclusion}
The permutation grid of $w=\w$ has exactly $155$ rook placements, and $155\equiv 3\pmod 4$. Hence Conjecture 3.10 of~\cite{LW} is false. The data in~\cite{LW} for $r\le 108$ is correct; the first count $\equiv 3\pmod 4$ is larger than $108$. The other half of the conjecture (that $4$ and $12$ never occur) is still open; we found neither count for $n\le 10$. A corrected statement might say which numbers occur for each fixed $n$, but we do not have a guess for all $n$. We thank Lewis and Won for their interesting paper and its clear statement of the evidence.

\appendix
\section{Verification code}
The following Python 3 script (standard library only) lists all rook placements on $\Grid(w)$ by backtracking: for each across word in turn it chooses one white square, never using the same down word twice. It runs in well under a second.
{\small
\begin{verbatim}
# List all complete rook placements on the permutation grid Grid(w).
# The black square of row i is in column w(i). Rows and columns are numbered 1..n.
from collections import Counter

def words(w, transpose=False):
    n = len(w)
    black = {(i, w[i - 1]) for i in range(1, n + 1)}
    out = []
    for a in range(1, n + 1):             # a = row (across words) or column (down words)
        cur = []
        for b in range(1, n + 2):         # walk along the line; b = n+1 ends the last word
            sq = (b, a) if transpose else (a, b)
            if b <= n and sq not in black:
                cur.append(sq)
            else:
                if cur: out.append(cur)
                cur = []
    return out

def placements(w):
    across, down = words(w), words(w, transpose=True)
    if len(across) != len(down): return []
    down_of = {sq: k for k, d in enumerate(down) for sq in d}
    used, chosen, found = [False] * len(down), [], []
    def place(k):                        # choose the rook of across word number k
        if k == len(across):
            found.append(list(chosen)); return
        for sq in across[k]:
            d = down_of[sq]
            if not used[d]:              # never two rooks in the same down word
                used[d] = True; chosen.append(sq)
                place(k + 1)
                used[d] = False; chosen.pop()
    place(0)
    return found                         # all down words are then used, as #across = #down

for w in ["25314", "263154", "25143", "27481635"]:
    print(w, len(placements([int(c) for c in w])))
P = placements([2, 7, 4, 8, 1, 6, 3, 5])
print("rooks in every placement:", sorted(set.intersection(*[set(p) for p in P])))
col = lambda p, r, lo, hi: [c for (i, c) in p if i == r and lo <= c <= hi][0]
T = Counter((col(p, 3, 1, 3), col(p, 7, 1, 2), col(p, 6, 7, 8)) for p in P)
for key in sorted(T): print("columns of rooks in R3W, R7W, R6E:", key, "->", T[key])
\end{verbatim}
}
Its output is:
{\small
\begin{verbatim}
25314 1
263154 5
25143 6
27481635 155
rooks in every placement: [(1, 1), (1, 7), (2, 4), (2, 8), (8, 3)]
columns of rooks in R3W, R7W, R6E: (2, 1, 7) -> 25
columns of rooks in R3W, R7W, R6E: (2, 1, 8) -> 38
columns of rooks in R3W, R7W, R6E: (3, 1, 7) -> 25
columns of rooks in R3W, R7W, R6E: (3, 1, 8) -> 38
columns of rooks in R3W, R7W, R6E: (3, 2, 7) -> 11
columns of rooks in R3W, R7W, R6E: (3, 2, 8) -> 18
\end{verbatim}
}

\section{AI disclosure}
I used Anthropic's Claude (Claude Opus 5.5) to find the conjecture, correct and verify the counterexample with code, and format the note and its references. I reviewed the note.

\end{document}